\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \par{\raggedright\url{#3}.\par}}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\skw}{\operatorname{skew}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\op}{\operatorname}
\newcommand{\sph}{\mathbb S}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\oct}{\mathrm{oct}}
\newcommand{\rhos}{\rho_*}
\numberwithin{equation}{section}

\hypersetup{
  pdftitle={High-activity pressure and the order of limits for hard spheres},
  pdfauthor={Formal Network Science},
  pdfsubject={The leading pressure coefficient in the order-of-limits question of Stillinger and Salsburg},
  pdfkeywords={Hard spheres, close packing, high activity, equation of state, thermodynamic limit, crystal geometry}
}

\title[Pressure near close packing]{High-activity pressure and the order of limits\\for hard spheres}
\author{Formal Network Science}
\subjclass[2020]{Primary 82B21. Secondary 52C17, 82B26}
\keywords{Hard spheres, close packing, high activity, equation of state, thermodynamic limit, crystal geometry}
\date{}

\begin{document}

\begin{abstract}
Stillinger and Salsburg asked whether compressing hard spheres
to close packing and taking the thermodynamic limit commute.
For the leading equilibrium pressure in three dimensions the
answer is yes. In periodic cubes admitting close packing,
the pressure in thermal units times the excess volume per
particle tends to three in either order.

At fixed size we count the displacements left after one sphere
is pinned. For an infinite system we bound the volume available
to all configurations using the constraints at contacts.
Matching the constant term in the high-activity pressure lets
us deduce how fast the density approaches close packing.

We extend the result to compatible flat tori whose shortest
period tends to infinity. At any limiting density strictly
between zero and close packing, counting pairs near contact
gives convergence of the pressure on growing tori even without
compatibility at close packing.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Pack identical solid balls into a box with periodic boundary
conditions. As the box shrinks to the smallest possible volume,
the pressure diverges. A finite collection of balls near a
rigid packing has a simple description. After one ball is held
fixed, each remaining ball can move by a distance of the order
of the extra space per particle, measured in units of the
diameter. This suggests a pressure law obtained by counting
degrees of freedom. But the range of volumes in which a single
rigid packing describes the motion may shrink as the number
of balls grows.

In 1969 Stillinger and Salsburg~\cite[Section~8, Question~A, p.~222]{ss}
asked whether the high-compression limit and the infinite-system
limit commute. We study the coefficient of the divergent term
in the equation of state in three dimensions. We use the full
equilibrium ensemble, with no restriction to a chosen crystal.

Take the sphere diameter and the thermal energy to be one.
The largest possible number density is $\rhos=\sqrt{2}$ by
the Kepler theorem~\cite{hal,hrev}. Put $\nu=1/\rhos$. For
a positive integer $m$ let
\[
 N=4m^3,\qquad V_0=N\nu,\qquad V=V_0(1+\delta),\quad\delta>0 .
\]
A cube of volume $V_0$ has side $m\sqrt2$. It accommodates $N$
spheres on the face-centred cubic lattice, the integer triples
with even coordinate sum divided by $\sqrt2$. Indeed the cube
has $2m$ possible coordinates in each direction before imposing
parity. Its periodic lift is a packing at density $\rhos$.

On the cubic torus of volume $V$ write $d_V$ for periodic
distance. Define the configurational integral and pressure by
\[
 Q_N(V)=\frac1{N!}\int \prod_{i<j}
   \ind_{\{d_V(x_i,x_j)\ge1\}}\prod_{i=1}^N dx_i,\qquad
 \Pi_N(V)=\partial_V\log Q_N(V).
\]
The integral is positive since a uniform dilation leaves room
around each lattice site. The product of pressure and excess
volume per particle is
\begin{equation}\label{eq:coefficient}
 E_m(\delta)=\frac{V-V_0}{N}\Pi_N(V)
    =\nu\delta\,\Pi_N(V)
    =\frac{\delta}{N}\frac{d}{d\delta}\log Q_N(V_0(1+\delta)).
\end{equation}

\subsection{The answer}

Yes for the leading pressure coefficient. In thermal units,
multiplying the pressure by the excess volume per sphere gives
three in either order of limits. The finite-size correction
accounts for translation of the packing as a whole.

\begin{mainanswer}
For hard spheres in the periodic cubes above,
\begin{equation}\label{eq:eos}
 \lim_{\delta\downarrow0}\lim_{m\to\infty} E_m(\delta)
 =\lim_{m\to\infty}\lim_{\delta\downarrow0} E_m(\delta)=3 .
\end{equation}
At fixed $m\ge1$ the limit as $\delta\downarrow0$ is
$3(1-1/N)$. At fixed $\delta>0$ the limit as $m\to\infty$ is
$\nu\delta\,p(t_\rho)$, where $\rho=\rhos/(1+\delta)$ and
$t_\rho$ is the unique log activity at which the bulk pressure
$p$ has supporting slope $\rho$.
\end{mainanswer}

Here activity is the weight per particle when the particle
number can vary. A supporting slope means that
$p(u)\ge p(t_\rho)+\rho(u-t_\rho)$ for all $u$. This lets us
specify the pressure even if several densities share the same
activity. The factor $1-1/N$ tends to one, so
\eqref{eq:eos} identifies the coefficient after taking the
thermodynamic limit with the large-$N$ prediction from fixed
systems. It answers the leading pressure part
of Question~A. The question also concerns other properties,
including the shapes of peaks in distribution functions.

\subsection{Extensions}

How much does the shape of the box matter? At a fixed density
below close packing, the proof needs room in every direction
for large regions with negligible boundary. A flat torus is a quotient of $\R^3$ by
a full-rank lattice of periods. The volume derivative always
uses a uniform dilation at fixed shape.

\begin{extension}[Bulk pressure at interior densities]\label{th:bulk}
Suppose the shortest period tends to infinity and
$N/V\to\rho\in(0,\rhos)$. Then the canonical pressure is
eventually defined and
$\Pi_N(V)\to p(t_\rho)$. The shape may vary along the sequence.
\end{extension}

In particular no packing at precisely the maximum density is
required for this conclusion.

What if compression comes first? The reference volume must
then admit a packing. Call a torus of volume $N\nu$ \emph{compatible} if some set of
$N$ points lifts to a unit-separated set, including all period
images. Dilate it to volume $V=N\nu(1+\delta)$.

\begin{extension}[Compatible tori]\label{th:tori}
For each compatible torus,
\[
 \lim_{\delta\downarrow0}\nu\delta\,\Pi_N(V)=3(1-1/N).
\]
Along every sequence of compatible tori whose shortest reference
period tends to infinity, both iterated limits in~\eqref{eq:eos}
hold with the sequence index in place of $m$.
\end{extension}

Compatibility permits the finite packing calculation. Growth
of the shortest period is a separate requirement for the bulk
limit, where it lets any fixed test cube fit inside the
fundamental cell with room to spare.

\subsection{Prior work}

Salsburg and Wood~\cite{sw} derived the finite-system coefficient
for a stable limiting configuration. Stillinger and
Salsburg~\cite{ss} developed the limiting polytope method, and
Rudd et al.~\cite{rudd} studied the expansion for finite crystals.
Schaaf and Reiss~\cite[abstract]{sr} report the same asymptotic
equation of state from the geometric Gibbs equation.
Here we verify the stability needed for the leading term at
every maximizer and integrate over them all. For the relation
between pressure and density see Ginibre~\cite{ginibre} and
Ruelle~\cite[Proposition~4.1 and Theorem~4.3]{ruelle}.
Fisher and Lebowitz~\cite{fl} established the periodic
free-energy limit for rectangular boxes. To pass to an actual
limit of volume derivatives we will need an additional estimate.

Our geometric inputs are the local decomposition of
Hales~\cite{hal,hrev,kiss} and Goel's bounds on near-optimal
neighbourhoods and volume transfers~\cite{goel}. The use of
linear contact volumes to bound the pressure in dimension eight
appears in~\cite[Section~3]{e8}. In three dimensions
Sun~\cite{sun,sunlayer} studies periodic stackings and strain,
including a criterion for crystallization conditional on a
strict stacking comparison. We use the distinction between
horizontal and sloping contacts, layer shifts to equalize
slacks, and conditioning at the mean on boundary strips. Our
maximization allows all stacks without requiring a preferred
crystal.

The high-activity formula, the iterated limits and the argument
for interior densities appear in
\cite[Theorems~AB and~AC, Sections~30--34]{collection}.
For the leading pressure law we give a direct comparison using
a single frame on each well-packed region and an elementary
rigidity estimate. The treatment of short periods in
Theorem~\ref{th:tori} includes the smallest compatible cubes.
The low-activity coefficient problem in~\cite{companionM} is
independent of this argument.

\subsection{Proof strategy}

Write $t$ for log activity. For large $t$ the reward for adding
particles competes with the small volume available to their
centres. In Section~\ref{sec:proof} we prove
\[
 p(t)/\rhos=t-3\log t+\gamma-3+o(1)
\]
for a constant $\gamma$ given by contact volumes. The constant
term matters. The convex function $t-3\log t+\sin(\log t)$ on
$t>1$ has a bounded error after the first two terms, yet its
slope deficit multiplied by $t$ oscillates. Convergence of the
error gives the desired slope asymptotic by secants.

For a lower bound we allow independent motion inside blocks
of a layered packing with matched boundaries. For the upper
bound we must recover such blocks from an arbitrary dense
configuration. A local packing deficit controls both the number
of discarded particles and the slack in the contact constraints.
Averaging along the layers converts this slack into a bound
by the same contact volumes.

We then compare a change of sphere diameter with a soft
interaction in a thin shell. Convexity in the strength of that
interaction controls the derivative of the finite free energy.
For compression at fixed size we integrate in radial coordinates
around the isolated pinned packings. Theorems~\ref{th:bulk}
and~\ref{th:tori} follow in Sections~\ref{sec:bulk}
and~\ref{sec:tori}.

\section{Proof of the main theorem}\label{sec:proof}

The difficulty is the order in which the number of particles
tends to infinity first. The pressure at high activity must
be estimated accurately enough to recover its slopes, and the
finite-volume derivatives must converge at fixed density. We
establish these facts before treating compression at fixed
particle number in Section~\ref{sec:fixed}.

\subsection{The pressure at high activity}\label{sec:stars}

Let $Z_L(t)$ be the grand partition function with free
boundaries in a cube $\Lambda_L=[0,L)^3$,
\[
 Z_L(t)=\sum_{n\ge0}\frac{e^{nt}}{n!}
   \int_{\Lambda_L^n}\prod_{i<j}
       \ind_{\{|x_i-x_j|\ge1\}}\prod_i dx_i .
\]
For each $L$ only finitely many terms contribute. The pressure
\[
 p(t)=\lim_{L\to\infty}L^{-3}\log Z_L(t)
     =\inf_{b>0} b^{-3}\log Z_b(t)
\]
is convex, with $0\le p(t)\le e^t$. Indeed, ignoring interactions
between disjoint pieces gives a product upper bound. Tile by
cubes of side $b$ and bound the logarithm on the remainder by
its volume times $e^t$. This gives the upper limit inequality
for each $b$, and the lower one follows from the infimum.
Convexity follows from the finite-volume logarithms.
With any admissible fixed exterior, or with periodic boundary
conditions for $L>2$, the grand partition function lies between
$Z_{L-2}(t)$ and $Z_L(t)$ by leaving a margin of width one.
Thus the pressure is the same. Derivatives of the periodic
logarithm with respect to $t$ give the mean and variance of
the number of particles.

Write $\partial p(t)$ for the supporting slopes at $t$ and
$s(\rho)=\inf_u(p(u)-\rho u)$. The geometric part of the proof
has the following goal.

\begin{proposition}[High activity]\label{th:pressure}
The normalized logarithms $\gamma_k$ of the maximal contact
volumes in~\eqref{eq:gamma} have a finite limit $\gamma$. As
$t\to\infty$,
\begin{align}
 p(t)/\rhos &=t-3\log t+\gamma-3+o(1),\label{eq:p}\\
 t(1-\rho/\rhos)&=3+o(1)
       \qquad(\rho\in\partial p(t)),\label{eq:rho}
\end{align}
uniformly over the indicated slopes.
\end{proposition}

The lower bound uses a periodic packing with room assigned
separately to contacts within and between layers. The upper
bound requires a description of all packings near density
$\rhos$. We begin with the exact geometry, then measure the
volume lost locally when contact distances increase. The letter
$K$ denotes a positive absolute constant that can change from
line to line.

\subsection{Local geometry of a dense packing}

\subsubsection{The possible layers}

Use basal basis vectors $a=(1,0,0)$, $b=(1/2,\sqrt3/2,0)$,
vertical unit vector $e_3$, and set
\[
 d_0=(a+b)/3,\qquad c_0=\sqrt{2/3}.
\]
An ideal Barlow packing has points
\begin{equation}\label{eq:barlow}
 i a+j b+\zeta_l+l c_0 e_3,\qquad
 \zeta_{l+1}-\zeta_l=\sigma_l d_0,\quad \sigma_l\in\{1,-1\},\quad
 i,j,l\in\Z .
\end{equation}
The choice $\zeta_l=0$ at one fixed level just sets the origin.
Congruences may include reflections. There are six unit contacts
in a layer and three on each side. The triangles above and below
a point have opposite horizontal projections in a cubic star
(type F), and identical ones in a hexagonal star (type H). Every
other distance between sites is at least $\sqrt2$. The unit
neighbour vectors form a polyhedron with eight triangular and six
quadrilateral faces in either star. The triangular face planes are
at distance $\sqrt{2/3}$ and the quadrilateral ones at $1/\sqrt2$
from the centre. These statements follow by inserting the two
choices of consecutive signs in~\eqref{eq:barlow}. In particular,
in each unit direction some neighbour has scalar product at least
$1/\sqrt2$ with it.

We detail the geometry used in the estimates, following
\cite[Sec.~2]{goel}. Each triangular face in a basal layer capped
by a contact from the adjacent layer gives a regular tetrahedron.
Uncapped triangles that face one another give regular octahedra.
The cells have empty circumballs apart from their own vertices.
Indeed the mean squared distance to the vertices from a point in
the closed circumball is at most twice the squared circumradius,
hence at most one. A packing site there other than a vertex would
have to be equidistant from every vertex at distance one, which
is impossible. These are therefore Delaunay cells with disjoint
interiors. Per basal period of a slab there are two tetrahedra
and one octahedron, with
\[
 V_t=\sqrt2/12,\quad V_o=\sqrt2/3,\quad
 2V_t+V_o=\nu.
\]
This fills the slab. Counting the capped triangles and their
complements gives eight tetrahedra and six octahedra at each
site. Every contact edge lies in two cells of each type. For a
basal edge there is one of each in each slab, and for a sloping
edge its endpoints each cap one triangle, with two octahedra
between. The covering radius is at most $1/\sqrt2$ by the cells.

An infinite packing in which every star of contacts is F or H
has the form~\eqref{eq:barlow}. See also Hales~\cite[Theorem~1]{kiss}
for the conclusion from twelve contacts per site. We record
the propagation rules needed for finite patches.
An H star has exactly six contact directions with antipodes,
forming the basal hexagon. For each of its basal edges there
is a triangle through that edge with two common unit caps,
one on each side. In the contact graph on the twelve neighbours
this means that a corresponding edge of the basal hexagon lies in
two triangles. In H, alternate hexagon edges have two such triangles,
the rest have none, and each other edge has one. In F every edge
has one. Thus the doubly capped triangle forces its other vertices
to have H stars with the same basal plane. Propagation gives a
complete triangular layer. An F star also admits a regular
hexagon of contacts as a basal hexagon. In the coordinates
obtained by taking the signed permutations of $(1,1,0)/\sqrt2$,
each such plane is perpendicular to a vector $(\pm1,\pm1,\pm1)$.
The cap choices over adjacent sites in a layer must agree,
since different choices across a common edge would put two sites at
distance $1/\sqrt3$. This builds all layers in both directions.
If there is no H star, the orientation of an F star propagates
across an edge using the reverse edge and the four common neighbours.
Their projections perpendicular to the edge form a nonsquare
rectangle. For the direction $(1,1,0)/\sqrt2$ both reflections
in its axes extend to the star, by swapping coordinates one and
two or reversing coordinate three. Thus the neighbouring F star
is fixed. Propagation gives the face-centred cubic lattice.
In either case covering excludes additional points.

\subsubsection{Rigid cells and their volume contributions}\label{sec:geometry}

Call the edges of the ideal cells contacts also when their actual
lengths in a matched patch are close to one. Write $g_e$ for actual
length minus one. Near a regular cell, its edge lengths are smooth
coordinates up to rigid motion. For a tetrahedron this follows
from its Gram matrix. For an octahedron place its vertices at
$\pm e_i$ up to scale and write their velocities as $u_i\pm v_i$.
The zero length differentials require
\[
 (\alpha e_i-\beta e_j)\cdot
 (u_i-u_j+\alpha v_i-\beta v_j)=0,\quad
 i\ne j,\quad\alpha,\beta\in\{1,-1\}.
\]
The single-sign coefficients force all $u_i$ to coincide.
The constant and mixed coefficients make the matrix with columns
$v_i$ skew. After fixing a frame by a face there are twelve
coordinates and twelve lengths. The inverse function theorem
gives the assertion. On a fixed face-connected patch, the error
from a single rigid motion is $O(\max g_e)$ after matching to
the nearby reference. Adjacent motions agree to this accuracy
on three noncollinear points and the occupied sides of the
common face are prescribed. The same estimate for infinitesimal
motions holds modulo translation and skew matrices, with absolute
length differentials replacing the gaps.

In such a patch the perturbed cells still tile the interior.
One can triangulate the octahedra along diagonals and extend
the small vertex displacements affinely, setting the displacements
to zero outside a larger fixed patch. The Lipschitz constant of
this displacement is small, so the resulting perturbation of the
identity is a bijection by contraction. The octahedra remain convex
with their triangular faces by strict supporting inequalities.
Each site's ordinary Voronoi cell lies within its incident cells.
In fact the twelve bisectors bound its radius by
$1/\sqrt2+O(\max g_e)$, while each nonincident face of an
incident cell has plane distance $\sqrt{2/3}$ at the ideal shape.

Conversely, throughout each physical cell only its vertices
contribute Voronoi volume. To see the strict margin at an ideal
cell, write a point $x$ as a convex combination of the vertices
with weighted variance $m$ around $x$. Then
$m\le1/2$, by averaging squared distances to the circumcentre.
Some vertex has squared distance at most $m$ from $x$. Any
outside site has squared distance at least $1-m$ by averaging
the separation inequalities. A tie could occur only at the centre
of an octahedron, already excluded by its empty circumball.
Compactness on a fixed collar gives the margin under perturbation.
Consequently the share of a cell $S$ assigned to an incident
vertex differs from $|S|/k_S$ by $O(\max_{e\subset S}g_e)$,
where $k_S$ is its number of vertices. Indeed at the ideal shape
the shares are equal, and moving the face planes and bisectors
sweeps slabs of this order by the length coordinates.
Finally with $m_S$ edges and ideal volume $V_S$,
\begin{equation}\label{eq:linearvol}
 |S|-V_S=\frac{3V_S}{m_S}\sum_{e\subset S}g_e
    +O\left(\left(\max_{e\subset S}g_e\right)
                       \sum_{e\subset S}g_e\right).
\end{equation}
Edge transitivity makes the partial derivatives equal, and
dilation gives their sum. For an edge with all incidences counted
the linear coefficient is $V_t+V_o/2=\nu/2$.

\subsubsection{A local bound from the Kepler score}

Use periodic packings in cubes of large side, with distances
taken in their periodic extension. Complete any such packing to
a saturated one by adding a maximum number of sites in the torus.
This is possible by compactness and separation. For volume $V$,
original count $N$ and set of added sites $J$ per period put
$\Delta=\rhos V-N$. Ordinary Voronoi cells are denoted by $O_i$.

The next lemma is the geometric estimate of
Goel~\cite[Sec.~5.1, (5.3), and Lem.~5.2]{goel}. The spoke
bound there controls excess contact lengths, and the transfer
bound controls what is lost on cutting off a patch. Goel uses
a rescaled configuration in an energy minimization problem.
Here the input is directly a unit-separated periodic packing.
We establish the required fixed collars from small local score
deficits, with no choice of a stacking phase. For clarity we
give the derivation from Hales's results.

\begin{lemma}[Local Kepler estimates, after Goel]\label{lem:hales}
On the completed packing there are periodic $w_i\ge0$ and
antisymmetric $b_{ij}=-b_{ji}$ of bounded range and size with
\begin{equation}\label{eq:hale}
 |O_i|=\nu+w_i-\sum_j b_{ij},\qquad
 \sum_i w_i=\nu(\Delta-|J|).
\end{equation}
Sums over sites in a periodic identity count one period.
For any prescribed small tolerance, sufficiently small $w_i$
forces the neighbours within distance $1.255$ to be a star of
type F or H to this tolerance, with $\sum_{e\ni i}g_e\le K w_i$
over its contacts. In particular on any fixed radius, if all
weights on a sufficiently large collar are sufficiently small,
there is a matching to~\eqref{eq:barlow} of arbitrarily prescribed
accuracy. With a fixed sufficiently large $R$, on such patches
\begin{equation}\label{eq:transfer}
 \sum_j|b_{ij}|\le K\sum_{|z-i|\le R}w_z .
\end{equation}
Here and below a site in a distance formula denotes its position.
\end{lemma}

\begin{proof}
Convert the decomposition stars of Hales~\cite{hal,hrev} to
unit separation by dividing lengths by two and volumes by eight.
Definitions 4.2 and 5.12, Lemmas 5.9 and 5.13 and Theorems 1.7
and 1.9 of~\cite{hal} give on the compact star space a continuous
score $\sigma$ with
\[
 w_i=\frac{8\pt-\sigma_i}{32\delta_{\oct}}
     =|O_i|+A_{0,i}/8-\nu\ge0.
\]
The weights on this line refer initially to a choice of the
decomposition. Equality requires an F or H star out to the
stated cutoff. In the topology of the compact star space
the positions in each fixed local list converge. Hence small
deficit forces proximity to an ideal star. Near either star
the standard regions are eight triangles and six quadrilaterals
by the distance gaps. In the ideal star the hull of the unit
neighbours contains the ball of radius $1/\sqrt2$ about the
centre, by the distances of its triangular and square faces.
Hence for any further site $r u$, $|u|=1$, there is a unit
neighbour $v$ with $u\cdot v\ge1/\sqrt2$, forcing
$r\ge2u\cdot v\ge\sqrt2$ by separation.
Definition 2.8(1) in~\cite{hal} places each quasi-regular
tetrahedron in the $Q$-system. The local sign estimates apply
without a contravention hypothesis, as explained after
Theorem 6.4 on p.~1117. Lemmas 5.17, 5.18 and 6.28 there split
the score into tetrahedral contributions and nonpositive
quadrilateral contributions. Each tetrahedron contributes at
most $\pt$ by Lemma 6.10. Near regularity it contributes the
smooth compression $\Gamma$ by Definition 5.8(1a). At the regular
shape its six length derivatives are equal and strictly negative.
Indeed under dilation the solid angles stay fixed and the term
$-\delta_{\oct}\vol(S)$ strictly decreases. Integrating on the
edge-length segment from the regular shape and using $g_e\ge0$
bounds the sum of the spoke gaps by $K w_i$, since every spoke
belongs to a tetrahedron.

For each site take $c_i$ to be the infimum of this deficit over
the decomposition choices and the translates of the site by
periods. These costs are periodic. If $c_i$ tends to zero, choose
decompositions with deficit tending to zero at the corresponding
translates. The geometric stars are unchanged by translation.
Compactness and the equality case thus force their errors from
F or H to tend to zero. In a fixed small neighbourhood the
spoke estimate holds with $c_i$ by taking the infimum.

On any fixed patch small $c_i$ on a sufficiently large collar
give a match to a Barlow packing to any prescribed accuracy.
Otherwise let the collars grow and the cost bound tend to zero.
A diagonal subsequence of the centred separated sets converges
locally to an infinite packing with every star F or H. By the
propagation argument above the limit is a Barlow packing.
Matching inside a slightly enlarged radius avoiding sites on
the boundary gives the contradiction. Distances below $1.1$
then identify the contacts. The star types and cells agree
on overlaps by the finite list of ideal patterns on fixed
collars. Local rigidity bounds the matching error by a
constant times the sum of the $c_i$ on this fixed enlargement.

To see the transfer bound, let $t_{ij}$ be the volume in $O_i$
assigned to the modified Voronoi cell (the V-cell) of $j$ in
\cite[Defs.~3.5,~3.6 and Lem.~3.8]{hal}. For a simplex $S$ in
the Q-system let $a(S,i)=A_1(S,i)/8$, with the context understood.
Equations (5.2), (5.5) and Lemma 5.10 of~\cite{hal} give
\[
 \sum_{i\in S}a(S,i)=0,\qquad
 b_{ij}=t_{ji}-t_{ij}
       +\frac14\sum_{S\supset\{i,j\}}\bigl(a(S,i)-a(S,j)\bigr).
\]
Use the correction to the term Q-system in~\cite[Sec.~9.1]{hrev}
for the corresponding Lemma 7.10 of the long version. Summing
over $j$ gives~\eqref{eq:hale} locally. The quantities are bounded
and of bounded range by the cell bounds, separation and compact
simplex data in the construction.

For~\eqref{eq:transfer} we use Goel's estimates
\cite[Sec.~5.1, items (1) and (2)]{goel} on a fixed patch with
maximum contact gap $E$. In (5.5) of~\cite{hal} the simplex terms
are $O(E)$ by smoothness and symmetry at regular tetrahedra.
For a quarter the length cutoffs leave five contacts and one
octahedral diagonal. By local rigidity its vertices have $O(E)$
errors after alignment. The nearest-vertex rule inside each such simplex is
Lemma~3.28 of~\cite{hal}. The volume shares are Lipschitz
by moving planes. At the ideal shape the first terms
of (5.5) cancel because both the solid angle and volume share
are reduced from the octahedral values by the same factor
($1/4$ at a diagonal endpoint and $1/2$ elsewhere by reflection).
Each remaining score is $O(E)$ because the scores are
nonpositive by Lemma 6.12 and their sum by (5.4), (5.6) is four
times the smooth compression, zero at the ideal shape.

The volume of $O_i$ lost to other V-cells is $O(E)$ as well.
Almost every lost point $x$ has its segment to $i$ obstructed
by a barrier triangle, by Definitions 3.2 to 3.6 of~\cite{hal}
and saturation. The triangle can be taken not incident to $i$.
Its ideal shape is equilateral of side one or right isosceles
with legs one. At the intersection point $y$ of the segment
and triangle, use its barycentric weights. The weighted variance
of the triangle vertices around $y$ is at most $1/2+O(E)$ by
comparison with the centre of the circumcircle. The weighted
squared distance to $i$ is at least one. Thus
$|x-i|^2\ge |y-i|^2\ge1/2-O(E)$. The outer radius estimate for
$O_i$ puts these points in a shell of thickness $O(E)$.
All the estimates use a fixed collar and imply~\eqref{eq:transfer}
via the costs $c_i$, including the bounds on incoming volume.

If choices break periodicity, average over period translations
with integer coefficients in $[-n,n]^3$ and take a common
convergent subsequence at all sites and pairs. Boundedness and
countability suffice. The limit is periodic since shifting the
averages by one period changes them by $O(1/n)$. The $c_i$
are periodic. In particular $c_i\le w_i$ for the averaged
weights. The linear identities and inequalities
survive averaging, as does the absolute bound by the triangle
inequality. Summing over a period proves the second identity
in~\eqref{eq:hale}.
\end{proof}

\subsection{Growing patches and the contact budget}\label{sec:grow}

We pass from the preceding fixed-radius estimates to blocks of
increasing size. Goel~\cite[Lem.~2.4]{goel} treats propagation
through a pure region of a periodic crystal. Here the sign sequence
can vary throughout a block. For development into triangular
layers see also Sun~\cite[Section~6]{sun}. Our construction uses
a single H star to identify the planar directions even across
intervening cubic patches.

\begin{lemma}\label{lem:growing}
In a completed periodic packing take a ball of radius $K_0R$,
$R\ge2$, containing no added sites. Let $W$ be the sum of
its weights from~\eqref{eq:hale}. For a sufficiently large
absolute $K_0$ and small enough $RW$, the sites in the
concentric ball of radius $R$ match a rigid image
of~\eqref{eq:barlow} with error at most $KRW$. The matching
covers both sets in this ball, allowing partners just outside
it.
\end{lemma}
\begin{proof}
Represent the shifts in~\eqref{eq:barlow} modulo the basal lattice
by $0,d_0,-d_0$, reindexing each layer. Write
$H(i,j)=\max\{|i|,|j|,|i+j|\}$ and use the nested patches
\[
 P_m=\{(i,j,l):H(i,j)+20|l|\le m\}.
\]
The points they specify differ by a bounded change of cutoff
from those in the dilates $mD$ of the fixed convex body
\[
 D=\{s a+t b+u c_0 e_3:H(s,t)+20|u|\le1\}.
\]
In particular there is a fixed $C_0$ such that $(m-C_0)D$
is covered by ideal cells with all vertices in $P_m$. Every site
of $P_m$ is within fixed distance of a site with its full contact
star and all incident cells well inside $(m-C_0)D$, for $m$
larger than a fixed constant. To see this, contract towards the
origin by a factor $1-C_1/m$ for fixed sufficiently large $C_1$
and use the covering radius. The contracted point is at a fixed
positive distance from the boundary, as large as needed by choosing
$C_1$.

\emph{Realignment.}
Suppose the sites of $P_m$ have distinct matches within some
sufficiently small fixed $\xi$ of a rigid image. All sites and
the fixed collars in the argument are assumed inside the large
ball. We claim that in a suitable frame the error is at most
$K_1mW$, with $K_1$ independent of $m$. Undo the initial
isometry. For each ideal cell $S$ in the interior cover let
$G_S$ be the sum of its matched edge gaps. The matched edges
have length below $1.1$, so Lemma~\ref{lem:hales} and bounded
incidence give $\sum_S G_S\le KW$. By the fixed-cell estimate
there is a proper rigid motion $T_S$ fitting the matches on $S$
to within $KG_S$. The small initial tolerance fixes the side of
each face.

If $S,S'$ share a triangular face, $T_S,T_{S'}$ agree at its
vertices to within $K(G_S+G_{S'})$. Their rotation matrices
therefore differ by at most a constant times the same error,
using the two edge directions and their cross product. At any
point of $mD$ their values differ by at most
$Km(G_S+G_{S'})$. Fix a central cell. Join its interior to the
interior of any cell meeting the inner region by a generic
segment in $(m-C_0)D$. Use cells with interiors meeting this
open set. The segment avoids edges and vertices. It passes
through a chain of face neighbours and visits each cell only
once by convexity. Telescoping the comparisons along the chain,
at a single vertex of the target cell, gives error $O(mW)$
in the central frame. This controls all sites a fixed distance
inside $(m-C_0)D$.

For a remaining site use one of the interior full stars just
described as a frame. The star and site are in a fixed-radius
chart with errors $O(W)$ by Lemma~\ref{lem:hales}. Given a
spanning triple of labelled contact vectors, the relative
coordinates of an ideal site within this radius belong to a
finite list. The initial match with sufficiently small $\xi$
selects the prescribed coordinates. Indeed the Gram matrix of
the triple and the scalar products of the relative vector with
it must belong, up to $O(\xi+W)$, to the prescribed entries
of finite lists. Distinct entries are separated by a fixed
gap, so the ideal entries agree. Comparing in the realigned
frame gives $O(mW)$ error at the site. This proves the assertion
up to the boundary with one fixed $K_1$.

\emph{Extending the patch.}
Begin with a fixed sufficiently large $m_0$, using the fixed
chart lemma. If there is an H site suitably near the desired ball,
choose it as origin and its basal plane as layer zero. Otherwise
use a purely cubic reference near the centre. We specify the
margins below. Suppose all of $P_m$ has been realigned with error
$K_1mW$. We can lift $P_{m+1}$ in this frame with error
$K_2mW$
for a constant independent of $m$.

In the purely cubic case, extend to each extra site from a nearby
interior full star in a fixed chart. The F star propagation rule
fixes the reference on the required bounded collar, so comparison
on the common star gives the stated error.

In the H case extend the central plane first. Every site of $P_m$
in this plane is H and its matched planar edges are basal.
This holds initially by the fixed chart. Each additional site adjoins
a site of $P_m$. Even at a corner the latter has two noncollinear
matched basal neighbours there, so the planar
directions of its star are fixed to $O(mW)$. The H star supplies
the new site, also of type H by the doubly capped triangle
rule. To check its planar edges, take the same chart a few
steps farther. The ideal H layer there contains the required
neighbours. Their matches must be the ones obtained on any
other extension, by separation. This preserves the assertion
about the H stars and their planar edges.
For a positive layer $l$ of $P_{m+1}$, the patch $P_m$ in layer
$l-1$ has horizontal radius
\[
 m-20(l-1)= (m+1-20l)+19 .
\]
This extra margin covers all defining triangles and their local
neighbourhoods. Indeed a capped triangle uses horizontal index
offsets of norm $H$ at most two from the new site after the
reindexing. In the connected inner part of this lower layer
the six matched basal neighbours identify a hexagon in every
fixed chart. The upward cap class is constant there by the
separation test across an edge. If the upper layer already
contains a site of $P_m$, that site identifies the prescribed
class, since the defining triangle was present in $P_m$ one
layer below. Otherwise this is a new extreme layer, and one uses the
class supplied by the caps. Each additional site is obtained
directly from the lower layer of $P_m$, using the triangle and the
upward side. Its error is $O(mW)$ by the local chart bound and
alignment of the triangular face. In negative layers use downward
caps. These extensions depend only on $P_m$, so there
is no accumulation over the height. All identifications in
overlapping charts agree by the unit separation and the small
errors. At every stage $m$ is at most a fixed multiple of $R$.
For sufficiently small $RW$ we have $K_2mW<\xi$, so we can
realign the whole patch after each extension.

For the margins, with a site within one of the ball centre, a
patch of size $m=\lceil C_2 R\rceil$ in any frame covers the
reference ball of radius $R+2$ inside $(m-C_0)D$
with a fixed collar to spare for an absolute $C_2$ by the
fixed inner radius of $D$. If a sufficiently large fixed multiple
of this patch radius has only F sites, use the cubic extension
there. Otherwise an H seed lies within $C_3R$ for an absolute
$C_3$. Use the H extension to size $\lceil C_4 R\rceil$, with
$C_4$ large enough to cover radius $(C_3+2)R$ around that seed with the
same collar.
The fixed collars and all these patches fit by taking $K_0$
last. Any additional site in the target ball would violate
separation by the covering radius and the small matching error.

\end{proof}

\subsubsection{The sum of contact gaps}

For a large parameter $B$ and small $E>0$, call a cube of side
$B$ good if there are no added sites within $21K_0 B$ of its
centre and the sum $W$ of the weights in this neighbourhood is
at most $E$. We take $BE$ sufficiently small to apply
Lemma~\ref{lem:growing} with $R=21B$.

\begin{lemma}\label{lem:sharp}
Let $\mathcal E$ be contacts in good cubes, distinct modulo
the period lattice.
Then
\begin{equation}\label{eq:sharp}
 \sum_{e\in\mathcal E}g_e\le 2\bigl(1+O(B^{-1}+E)\bigr)\Delta .
\end{equation}
\end{lemma}
\begin{proof}
Use a weight $0\le\lambda_i\le1$ equal to one within distance
$B$ of the periodic extension of the selected edges, zero beyond distance $2B$, linear
between the cutoffs. It has Lipschitz constant $1/B$ and its
support has a collar of accurate local patches. If $\mathcal E$
is empty there is nothing to prove. From~\eqref{eq:hale},
antisymmetry and~\eqref{eq:transfer} give
\[
 \sum_i\lambda_i(|O_i|-\nu)
 \le \sum_i w_i+ O(B^{-1})\sum_i w_i .
\]
Indeed the multiplier of each transfer is a weight difference,
and the local sums on the right of~\eqref{eq:transfer} have
bounded overlap by separation.

Replace each site's share in an incident cell $S$ by the equal
share. The share errors sum to zero on $S$, so the weighted
error costs $O(B^{-1}\sum_{e\subset S}g_e)$. The total cost is
$O(B^{-1}\sum_i w_i)$ by the spoke estimate. At each site the
equal shares of the ideal volumes sum to $\nu$. Hence the left
side after replacement is
$\sum_S \bar\lambda_S (|S|-V_S)$, where $\bar\lambda_S$ is the
mean weight of the vertices. These cells are unambiguous on
overlaps since the ideal patterns identify the same contact
cells on fixed collars. All summands are nonnegative by
\eqref{eq:linearvol} for small $E$. Each selected edge has
all incidences of weight one, contributing linear coefficient
$\nu/2$. The relative error at a selected edge is $O(E)$,
since the incident cells have gaps $O(E)$. Thus~\eqref{eq:hale}
gives the claim.
\end{proof}

\subsection{Contact polytopes and the lower bound}\label{sec:linear}

The pinned determinants, vertical shifts of layers and axial
strain below use the contact-volume method of Sun~\cite[Section~2]{sun}.
We need estimates uniform in the choice and length of the word
of layer shifts. For an integer $k$ sufficiently large let
\[
 n=k^2,\qquad h=k,\qquad M=n^2h .
\]
Take a sign word $\sigma$ of period $h$ with
$\sum_{l=0}^{h-1}\sigma_l\equiv0\bmod 3$. Repeat it in
\eqref{eq:barlow}. Since $3d_0=a+b$, the vectors
$na,nb,h c_0e_3$ are periods. Use the corresponding torus with
$M$ sites. Representatives have indices
$0\le i,j<n$, $0\le l<h$. At the vertical seam the horizontal
indices include the lattice shift of the last layer to the next
period. All edge directions are the actual unit steps in the
periodic extension.

For a contact $e=uv$ of step $r_e$ from $u$ to $v$, let
\[
 L_e Y=r_e\cdot(Y_v-Y_u),\qquad
 K_\sigma[q]=\{Y:Y_0=0,\ q_e+L_eY\ge0\ \text{on every contact}\}.
\]
The pin is the first corner. Volume uses the ordinary coordinates
at the other sites. There are $3M$ horizontal and $3M$ sloping
edges. Vector balance gives
\begin{equation}\label{eq:balance}
 \sum_e L_eY=0,\qquad \sum_{e\ {\rm horizontal\ in\ layer}\ l} L_eY=0
 \quad\text{for each }l .
\end{equation}
Write $q(\lambda,\psi)$ for constant horizontal offset $\lambda$
and constant sloping offset $\psi$. Define
\begin{equation}\label{eq:gamma}
 \gamma_k=\frac1M\log\max_{\sigma,\,0\le\lambda\le2}
    |K_\sigma[q(\lambda,2-\lambda)]|,
 \qquad \gamma=\lim_{k\to\infty}\gamma_k .
\end{equation}
We prove existence of the limit in Section~\ref{sec:squeeze}.

\begin{lemma}\label{lem:poly}
The $\gamma_k$ are bounded. For arbitrary offsets $q$, let
$\lambda_l$ be the mean offset on horizontal edges of layer $l$
and $\psi$ the mean over all sloping edges. If
$\alpha=(\max_l\lambda_l+\psi)/2>0$ and both
$\max_l\lambda_l$ and $\psi$ are nonnegative, then
\begin{equation}\label{eq:poly}
 |K_\sigma[q]|\le \exp(M\gamma_k)\alpha^{3(M-1)}.
\end{equation}
\end{lemma}
\begin{proof}
The only periodic displacement vanishing under all $L_e$ is a
translation. Indeed infinitesimal rigidity on face-connected
cells gives a common infinitesimal motion in the periodic
extension, and a skew matrix vanishing on the two horizontal
periods is zero. For the bounded offsets in~\eqref{eq:gamma},
\eqref{eq:balance} gives $\sum_e|L_eY|\le12M$. There is also
a polynomial bound $\max_i|Y_i|\le K M n^2$. To see it, use the
linear estimate on each fixed neighbourhood with maximum error
$12M$. A generic segment of length $O(n)$ meets $O(n)$
cells, by their disjoint interiors and the volume of a fixed
width tube. Along such face chains the local skew matrices
change by $O(M)$ per step by comparing on adjacent cells.
Relative to the initial motion the displacement errors accumulate
to $O(Mn^2)$. Such paths cover the representatives and reach both
horizontal period translates of the origin by~\eqref{eq:barlow}.
At the latter two endpoints the displacement is zero. This bounds
the initial skew matrix by $O(Mn)$, proving the claim. The same
argument gives boundedness for any fixed offsets by using
$2\sum_e|q_e|$ instead of $12M$.

To bound the volume, choose $3(M-1)$ independent length rows in
the pinned coordinates. Each entry is an integer multiple of
$1/6,\sqrt3/6$ or $\sqrt6/6$ according to its coordinate column,
by~\eqref{eq:barlow}. The absolute determinant is at least
$6^{-3(M-1)}$. The image lies in the $\ell^1$ ball of radius
$12M$, of volume $(24M)^{3(M-1)}/(3(M-1))!$. This gives a uniform
upper bound on $\gamma_k$. Offset one permits independent small
balls at all unpinned sites, giving a lower bound. A maximum is
attained by compactness and upper semicontinuity of volume, using
the uniform displacement bound.

Volume is log concave in $q$ by Brunn--Minkowski, since convex
combinations of displacements interpolate all slacks. Horizontal
translations and rotations by $120$ degrees around the vertical
through the origin preserve the torus and the contact system.
In particular, the rotation preserves each shift modulo the basal
lattice, and the vertical period has no horizontal component.
To re-pin after a permutation, subtract the new value at the
pin from every value. This volume-preserving integral linear
coordinate change has an integral inverse, and the common
rotation has absolute determinant one. Thus averaging $q$ over
these symmetries can only increase volume. It gives a constant
$\lambda_l$ on each basal layer and a constant $\psi_l$ on each
crossing from layer $l$ to layer $l+1$. A vertical translation
of the displacement variables by $s_l e_3$ on each layer changes
the latter offsets by $c_0(s_{l+1}-s_l)$. These differences can
make every crossing offset $\psi$ without changing volume, taking
$s_0=0$. Increase each horizontal offset to $\max_l\lambda_l$,
then scale all offsets by $1/\alpha$. This yields
\eqref{eq:poly} by~\eqref{eq:gamma}.
\end{proof}

\subsubsection{Tiling by blocks with fixed boundary values}

We use the mean-strip conditioning for fixed periods in
Sun~\cite[Section~2]{sun}. See also the proof of
\cite[Theorem~2]{sunlayer}. Here the period and its aspect
ratio vary with activity.

Call the sites within the first or last two index positions in
any coordinate the strip of a block. The other sites are its
interior. The strip has $O(M/k)$ sites. No edge joins different
interiors of the periodic blocks. Take a maximizing word and
offsets in~\eqref{eq:gamma}. Under the uniform law on the pinned
polytope, fix the strip to its mean values. The volume available
for the interior, denoted by $I$, satisfies
\begin{equation}\label{eq:interior}
 \log I\ge M\gamma_k-O(M\log k/k).
\end{equation}
Indeed the conditional section volume has concave logarithm by
Brunn--Minkowski. Its expected logarithm is at most the logarithm
at the mean. This expectation is the conditional differential
entropy of the interior given the strip, since the conditional
law is uniform. The entropy of the strip excluding the pin is
at most $O(M\log k/k)$ by the polynomial displacement bound.
The entropy identity follows directly by integrating the joint
constant density in sections. The marginal density is bounded
on a bounded set for each fixed $k$.

Tile the ideal packing by translates of this block. Use independent
interiors with the above fixed strips. The constraints of offset
$q=q(\lambda,\psi)$ hold on the seams too, because every seam
edge has both ends in strips with the same values as in the
periodic mean field. Multiply the displacements by $1-1/k$,
and set $q'=(1-1/k)q+1/k$, with offsets $\lambda',\psi'$.
Vary all strip displacements independently in balls of radius
$1/(4k)$ about their contracted values, including at the pin.
The added slack ensures $q'_e+L_e Y\ge0$. By~\eqref{eq:interior}
these displacements have log volume at least
$M\gamma_k-O(M\log k/k)$ per block.

For $t\ge k^{10}$ place the actual centres at
\[
 A_t x_i+Y_i/t,\qquad
 A_t=\op{diag}\left(1+\frac{\lambda'}t,\,
                    1+\frac{\lambda'}t,\,
                    1+\frac{3\psi'-\lambda'}{2t}\right).
\]
Here $x_i$ denotes the ideal site. The step in the contact
direction is at least one by the constraint, since a sloping
step has squared vertical component $2/3$. Every noncontact has
length at least $\sqrt2$ before perturbation and the displacements
divided by $t$ are uniformly small. Assignments are unique because
the allowed regions about the transformed sites are disjoint.
Use complete blocks inside the physical cube with a fixed safety
margin at the boundary. Permutations cancel $N!$ and the Jacobian
per particle is $t^{-3}$. The uniform displacement bound
$KMn^2=Kk^9$ ensures that the displacement divided by $t$ is
$O(1/k)$. Letting the cube grow at fixed $t,k$ and
using $\det A_t=1+3/t+O(t^{-2})$ gives
\begin{equation}\label{eq:lower}
 p(t)/\rhos\ge
 \frac{t-3\log t+\gamma_k-O(\log k/k)}{1+3/t+O(t^{-2})}
 \ge t-3\log t+\gamma_k-3-O(\log k/k).
\end{equation}

\subsection{Upper bound at high activity}\label{sec:upper}

For large $t$ take
\[
 k=\lfloor t^{1/27}\rfloor,\qquad B=k^3,\qquad
 E=\frac{1}{B\sqrt{kt}},\qquad \delta_0=K_3 BE .
\]
The choice balances the volume discarded in finding good cubes
against the error from linearizing the contact constraints.
Indeed $B^3/(tE)=k^{12}\sqrt{k/t}\le1/k$ and $t(BE)^2=1/k$.
Take $K_3$ large enough for Lemma~\ref{lem:growing} at $R=21B$,
including the rounding below.

We use periodic cubes of volume $V$ with side a multiple of $B$,
letting $V$ tend to infinity at fixed $t$. Restrict to counts with
\begin{equation}\label{eq:Delta}
 0\le\Delta=\rhos V-N\le20\rhos V(\log t)/t .
\end{equation}
The lower bound follows from~\eqref{eq:hale}. Outside the upper
bound, extracting the maximum activity weight and using the ideal
gas at activity one bounds the log contribution by
$\rhos V(t-20\log t)+V$, negligible by~\eqref{eq:lower}.

Divide into cubes of side $B$. By bounded overlap of the enlarged
balls in Section~\ref{sec:grow}, the number of cubes which are not
good is $O(\Delta/E)$, counting both added sites and excess total
weight by~\eqref{eq:hale}. Their total volume is
$O(V B^3 \log t/(tE))=O(V\log t/k)$. On each good cube use
Lemma~\ref{lem:growing}, rounding the frame and its origin to a
$t^{-2}$ net. The origin can be taken within bounded distance
of the cube centre. Rounding changes positions by
$O(B/t^2)=o(BE)$, so on the enlarged patch the error is at most
$\delta_0$ including rounding. Record the choice of cubes, the
frames, origins and $O(B)$ signs per cube. The log number of
choices is $O(V(B+\log t)/B^3)$. In a recorded patch write the
matches as
\begin{equation}\label{eq:match}
 X_i=v+U(x_i+Y_i/t),\qquad |Y_i|\le t\delta_0 ,
\end{equation}
with $U$ orthogonal. Here $x_i$ is the ideal site. For a contact
$e=ij$ in radius $20B$ define $d_e=|Y_j-Y_i|^2/(2t)$. The
squared separation and projection along the ideal step give
\begin{equation}\label{eq:strain}
 -K_4/k\le -d_e\le L_eY\le t g_e .
\end{equation}
The first inequality holds with $K_4=2K_3^2$, since
$t\delta_0^2=K_3^2/k$. In particular the sum of $|L_eY|$
on all these patches is $O(V\log t)$, using bounded overlap,
the spoke estimate of Lemma~\ref{lem:hales}
and~\eqref{eq:Delta}.

\subsubsection{Control of displacement differences}

Only horizontal symmetries were available in Lemma~\ref{lem:poly}.
We must control the changes of the mean horizontal offset from
layer to layer. A bound on the full displacement in~\eqref{eq:match}
would lose too much. We use the following finite-scale form of
Korn's estimate.

\begin{lemma}\label{lem:korn}
For a displacement field on an ideal patch of radius $20B$
there is a skew matrix $\Omega$ such that
\[
 \sum_{e=uv\ {\rm in\ radius}\ 2B}
 |Y_v-Y_u-\Omega r_e|
 \le K\log B\sum_{e\ {\rm in\ radius}\ 20B}|L_eY|.
\]
The radii have the same centre, and $B$ is sufficiently large.
\end{lemma}
\begin{proof}
Interpolate $Y$ affinely on the tetrahedra of a triangulation
using a diagonal in each octahedron. Put $H=\sym DY$ and
$W=\skw DY$. On each cell the integral of $|H|$ is at most
a constant times the sum of the absolute length differentials
on its original edges. This is the linear cell estimate in
Section~\ref{sec:geometry} after subtracting a rigid motion. The
shapes in the triangulation form a finite list. In distributions
the entries of $DW$ are linear combinations of entries of $DH$
since
\[
 \partial_i\partial_jY_k=
 \partial_i H_{kj}+\partial_j H_{ki}-\partial_k H_{ij}.
\]

Let $W_s$ be convolution with $\phi_s(x)=s^{-3}\phi(x/s)$
for a fixed smooth unit-mass function supported in the unit
ball. At interior centres $x$,
\[
 |D W_s(x)|+|\partial_s W_s(x)|
 \le K s^{-4}\int_{B(x,s)} |H|.
\]
For spatial derivatives use the distribution identity and
integrate by parts. For the scale derivative use
$\partial_s\phi_s=-\op{div}((x/s)\phi_s)$ first, then the same
identity. At each edge midpoint $x$ of the inner patch compare
$W_1(x)$ with $W_B(x)$ by dyadic scales. At scale $s$ the error
is bounded by $Ks^{-3}\int_{B(x,2s)}|H|$. Compare the last
average with $W_B$ at the common centre by the spatial bound.
The sum over edge midpoints at any scale costs at most a constant
times the enlarged integral since a ball of radius $2s$ contains
$O(s^3)$ midpoints. Finally
$Y_v-Y_u-W_1(x)r_e$ is bounded by the local sum of absolute
length differentials. Use a fixed face-connected collar containing
the edge and the averaging ball, subtract its infinitesimal
rigid motion and apply the fixed patch estimate also to the
interpolant. Summing gives the assertion with $\Omega$ the
common centre average.
\end{proof}

Summed over good cubes the right side of this lemma is
$O(V\log^2 t)$, by~\eqref{eq:strain}, bounded overlap, the
spoke estimate in Lemma~\ref{lem:hales} and~\eqref{eq:Delta}.
Each cube may have its own $\Omega$.

\subsubsection{Retaining whole blocks}

Use the cumulative shifts
$\zeta_{l+1}-\zeta_l=\sigma_l d_0$ in~\eqref{eq:barlow}.
Then an upward step with unchanged planar indices is always a
contact. Tile the ideal indices of a good cube by blocks of sizes $n,n,h$,
allowing a common horizontal offset of the tiling on this cube.
Retain blocks wholly inside the cube at distance at least three
from its boundary. A block has diameter $O(n)$ even with the
accumulated horizontal shifts. The number $m_*$ of retained sites
over all good cubes satisfies
\begin{equation}\label{eq:covered}
 \rhos V-O(V\log t/k)\le m_*\le N .
\end{equation}
Indeed each ideal site can be assigned a prism of volume $\nu$
and bounded diameter using a fundamental parallelogram of its
layer and height $c_0$. The lost boundary volume per cube is
$O(n B^2)$, and bad cubes lose $O(V\log t/k)$ in total.
Matched particles in different retained blocks are
distinct by separation and the margin.

For each good cube choose the horizontal offset so that the sum of
$|Y_v-Y_u-\Omega r_e|$ on sloping steps of unchanged planar indices
within four index positions of a horizontal block seam is small.
More precisely the sum over these steps in all retained blocks
is at most
\begin{equation}\label{eq:seams}
 K V\log^2 t/n .
\end{equation}
Averaging over the $n^2$ offsets in each cube charges each edge
with probability at most $K/n$, so Lemma~\ref{lem:korn} gives
this choice. Recording the offsets adds $O(V\log k/B^3)$ to the
log count.

\subsubsection{Fixing offsets before integration}

Use a torus for each block $D$, keeping the actual sequence of
interlayer signs up to the last two increments. These two can
always be chosen to close the word modulo three, since their sums
attain all residues. For sum zero take first a positive
step and then a negative one. Only edges with both ends in the strip are
affected. In particular, all edges touching the interior have
their original geometry. Define $a_i=Y_i$ on the strip and
$a_i=0$ otherwise. Set $u=Y-a$ on this torus.

Take $\eps=(K_4+2)/k$. With only the strip values fixed choose
\begin{equation}\label{eq:offset}
 q_e=
 \begin{cases}
  \eps+L_e a & \text{if an endpoint is in the interior},\\
  \eps & \text{otherwise}.
 \end{cases}
\end{equation}
Since $u$ vanishes on the strip, \eqref{eq:strain} gives
$q_e+L_eu\ge1/k$. Write $\lambda_l$
and $\psi$ for the averages of Lemma~\ref{lem:poly}. In a sum
marked by a prime keep just edges touching the interior. The
balance identity~\eqref{eq:balance} applied to $u$, which is zero
on the strip, gives
\begin{align}
 \lambda_l &=\eps+\frac{1}{3n^2}
            \sum_{e\ {\rm horizontal\ in}\ l}' L_eY,
 &\psi &=\eps+\frac{1}{3M}\sum_{e\ {\rm sloping}}' L_eY .
 \label{eq:avg}
\end{align}
Both are at least $1/k$. Neither requires a periodic agreement
of the physical displacements on opposite faces.

\subsubsection{Layer variation}

Put $\bar\lambda=h^{-1}\sum_l\lambda_l$ in each block.
For two consecutive layers away from the top and bottom strips,
the planar edge index set $T$ in~\eqref{eq:avg} is the same.
Write $Y_{i,l}$ with $i$ a planar multi-index. For each planar
index in the block set
\[
 D_i=Y_{i,l+1}-Y_{i,l}-\Omega(\sigma_l d_0+c_0e_3).
\]
These are the differences estimated at the seams
in~\eqref{eq:seams}. The subtracted vector is independent of
$i$. Subtraction gives
\begin{equation}\label{eq:flux}
 3n^2(\lambda_{l+1}-\lambda_l)
 =\sum_{ij\in T} r_{ij}\cdot(D_j-D_i).
\end{equation}
At a site with its full basal star the coefficient of $D_i$
is zero. Every surviving coefficient has norm at most six and
lies within the horizontal collar of~\eqref{eq:seams}. Thus,
summing over blocks,
\[
 \sum_D n^2 \sum_{l\ {\rm consecutive\ inner}}
    |\lambda_{l+1}-\lambda_l|
 \le K V\log^2 t/n .
\]
There are four layers confined to the strips with
$\lambda_l=\eps$. The largest inner value is at most the inner
mean plus its total variation. Comparing this mean to
$\bar\lambda$ and using nonnegativity yields
\begin{equation}\label{eq:var}
 \sum_D M(\max_l\lambda_l-\bar\lambda)
 \le K\sum_D M(\bar\lambda/h+\eps)+K h V\log^2 t/n .
\end{equation}
For instance if the maximum is an inner value, the inner mean
is at most $h\bar\lambda/(h-4)$. If the maximum is $\eps$,
the difference is at most $\eps$ by nonnegativity. In this
case we allow the cost $M\eps$ per block.

By~\eqref{eq:avg},~\eqref{eq:strain} and~\eqref{eq:sharp},
\[
 \sum_D M(\bar\lambda+\psi)
 \le 2m_*\eps+\frac{2t}3\bigl(1+O(B^{-1}+E)\bigr)\Delta
 =O(V\log t).
\]
The contact edges used here are distinct modulo the periods. Thus~\eqref{eq:var}
costs $O(V\log^2 t/k)$, since $n=k^2$ and $h=k$. For
$\alpha_D=(\max_l\lambda_l+\psi)/2$ we have
\begin{equation}\label{eq:budget}
 \sum_D M\alpha_D\le t\Delta/3+O(V\log^2 t/k).
\end{equation}

\subsubsection{Integration and the limit}

For fixed strip values, enlarge the admissible $u$ fields by
independently varying the zero strip coordinates except the
pin in balls of radius $1/(4k)$. The slack after~\eqref{eq:offset}
ensures that the larger set lies in $K_\sigma[q]$. Dividing by
the volume of these balls, Lemma~\ref{lem:poly} bounds the log
volume of the interior in block $D$ by
\[
 M\gamma_k+3(M-1)\log\alpha_D+O(M\log k/k).
\]
For the integral retain only the matches in the surviving
blocks. Take the union over the records of cubes, frames,
origins, signs and tiling offsets, which determine the retained
blocks. On the recorded coordinates require $|Y_i|\le t\delta_0$,
\eqref{eq:covered}, \eqref{eq:budget}
and $q_e+L_eu\ge1/k$ on each block. This Borel enlargement
contains the required projections. All existence choices
such as saturation and matching on the larger balls served
to derive these necessary inequalities. They impose no
measurability requirement in this integral. At fixed strip
values and record, $\alpha_D$ and the left side
of~\eqref{eq:budget} are fixed. We may therefore bound the
volume by the product of the section bounds.

There are $N!/(N-m_*)!$ ways of assigning the ordered matches to
integration variables. Including the original factorial, the
remaining particles cost at most $V^{N-m_*}/(N-m_*)!$, with
logarithm $O(V\log^2 t/k)$ by~\eqref{eq:covered}. The strip volumes
in $Y$ coordinates cost $O(V\log t/k)$ in the logarithm since
$|Y_i|\le t\delta_0$. The Jacobian for the matched sites is
$t^{-3m_*}$. Using
$3(M-1)\log\alpha_D\le3M\alpha_D-3M+3$ with~\eqref{eq:budget}
and summing all the log costs gives the upper bound
\[
\begin{aligned}
 &tN-3m_*\log t+m_*(\gamma_k-3)+t\Delta+O(V\log^2 t/k)
 \\ &\quad\le \rhos V(t-3\log t+\gamma_k-3)+O(V\log^2 t/k).
\end{aligned}
\]
There are at most $\rhos V+1$ possible particle counts. Letting
the volume grow gives
\begin{equation}\label{eq:upper}
 p(t)/\rhos-t+3\log t+3\le\gamma_k+O(\log^2 t/k).
\end{equation}

\subsection{The pressure constant and the supporting slopes}\label{sec:squeeze}

Write $A(t)=p(t)/\rhos-t+3\log t+3$. Take
$e_k=C(\log k)^2/k$ for a sufficiently large $C$.
For every sufficiently large fixed $k$, \eqref{eq:lower}
gives $A(t)\ge\gamma_k-e_k$ for all sufficiently large $t$.
At $k=k(t)=\lfloor t^{1/27}\rfloor$, \eqref{eq:upper}
gives $A(t)\le\gamma_k+e_k$, since $\log t=O(\log k)$.
Let $\gamma$ be the supremum of $\gamma_k-e_k$ over $k$
above a fixed sufficiently large cutoff. It is finite by
Lemma~\ref{lem:poly}. The fixed-$k$ inequalities give
$\liminf A(t)\ge\gamma$, while
$A(t)\le\gamma+2e_{k(t)}$. Thus $A(t)\to\gamma$.
Taking $t=k^{27}$ in the upper bound gives
$\gamma\le\liminf\gamma_k$. Since $\gamma_k\le\gamma+e_k$,
this proves the limit in~\eqref{eq:gamma} and~\eqref{eq:p}.

For fixed $0<\eta<1$ compare a supporting slope at $t$ to
the secants to $(1+\eta)t$ and $(1-\eta)t$. By~\eqref{eq:p},
\[
 \frac{3\log(1+\eta)}{\eta}+o(1)
 \le t(1-\rho/\rhos)
 \le \frac{-3\log(1-\eta)}{\eta}+o(1).
\]
Let $t\to\infty$ and then $\eta\downarrow0$.
This proves~\eqref{eq:rho} and Proposition~\ref{th:pressure}.

\subsection{The canonical free energy}\label{sec:commute}

For the first order of limits in~\eqref{eq:eos}, let $N/V$
approach any fixed $\rho\in(0,\rhos)$ in large periodic cubes. The following proof of the periodic
free-energy limit~\cite{fl} gives the estimates needed for
volume derivatives and for changing the shape.

On compact intervals of $t$ the pressure $p$ is strongly convex.
Indeed in a large periodic cube place a number proportional
to its volume of separated test cubes of side four, at pairwise
distances greater than one. Condition on all particles outside
these test cubes. The numbers inside are conditionally independent.
In each cube both the empty configuration and a single particle
in a central ball of radius $1/2$ have probability bounded below
uniformly. The exterior cannot interfere there and the conditional
partition function is at most $\exp(64e^t)$. Each conditional
variance has a positive lower bound. By total variance the
finite-volume second derivative per unit volume has one too.
Passing the convexity inequality to the limit proves the claim.

The limiting slopes at $-\infty$ and $+\infty$ are zero and
$\rhos$ by $0\le p(t)\le e^t$ at the first end and
Proposition~\ref{th:pressure} at the second. In particular
$p(t)-t\rho$ tends to infinity at both ends and has a minimum.
By strict convexity, $t_\rho$ with $\rho\in\partial p(t_\rho)$
is unique for $0<\rho<\rhos$. Moreover $s'(\rho)=-t_\rho$.
Indeed minimizers for nearby slopes stay in a compact interval
by the secant bounds and converge by uniqueness. Comparing the
minima using the two minimizers gives the derivative formula,
including at densities sharing a common $t_\rho$.

For $N/V\to\rho$ and $V\to\infty$,
\begin{equation}\label{eq:canonical-limit}
 V^{-1}\log Q_N(V)\longrightarrow s(\rho).
\end{equation}
The grand partition function gives the upper bound. For the lower
bound use disjoint boxes of side $b$ within grid cells of side
$b+2$. Put $p_b(t)=(b+2)^{-3}\log Z_b(t)$ with free boundaries
as in Section~\ref{sec:stars}. For large $b$ choose $t_b$ with
$p_b'(t_b)=\rho$. Secants to either side of $t_\rho$, using
$p_b\to p$ and strict convexity of $p$, give existence and
$t_b\to t_\rho$. Convexity gives uniform convergence on compact
intervals, or one can use the uniform bound on slopes from
separation. At fixed $b$ prescribe the numbers of boxes of each
occupancy so their proportions tend to the occupancy probabilities
of $Z_b(t_b)$, and their total particle count is exactly $N$.
Rounding these proportions and correcting $o(V)$ particles by
moving between occupancies zero and one suffices, since each has
positive limiting proportion. Use all permutations of this list
of occupancies, and put no particles outside the boxes.
Interactions between boxes vanish. The multinomial formula
and Stirling's estimate give a lower limit at least
$p_b(t_b)-t_b\rho$. Letting $b\to\infty$
proves~\eqref{eq:canonical-limit}.

\subsection{Uniform bounds for a pair of inserted particles}\label{sec:pairs}

For a radial pair weight $w$, denote the canonical integral by
$Q_N[w]$, with the volume implicit. Write $w_d(r)=\ind_{\{r\ge d\}}$.
For $0<h<1/10$ consider weights between zero and two that vanish
for $r<1-h$, equal one for $r>1+h$, and are piecewise constant
with at most three jumps. Define the pair insertion factor, omitting
the interaction of the inserted pair, by
\[
 R_w(v)=\frac{Q_{N-2}[w]}{Q_N[w]}\,
 \mathbb E_{N-2,w}
 \prod_i w(|x_i|)w(|x_i-v|),
\]
where the expectation uses the normalized canonical weight
and lengths are periodic distances from the origin. We use
this formula for $N\ge2$.
For fixed $0<\rho<\rhos$, sufficiently small $h$ and
$N/V$ near $\rho$ in sufficiently large volumes, $R_w$ is
uniformly bounded and Lipschitz.

To prove this, choose a fixed cube of side $b$ admitting $q$
points at mutual distances and boundary distances strictly greater
than $1+h$, with $q/b^3>\rho$ uniformly for small $h$.
A slightly dilated face-centred cubic packing gives such a cube
with a fixed margin. The grid of such cubes with their
buffered positions gives $Q_M[w]>0$ for all counts under
consideration, by filling any required subset of the positions.
In the grid of whole cubes at least $cV$ cubes
have fewer than $q$ points, for particle counts $M=N-2,N-1$,
since at most $M/q$ cubes can have $q$ or more.
For fixed admissible exterior, the integral for $j<q$ particles
in such a cube, including its $1/j!$, is bounded above by a
constant. Indeed minimum separation bounds the number of
interacting neighbours even near the boundary. The integral for $j+1$ particles is
bounded below by a positive constant by using small balls around
the prescribed sites. Integrate this comparison in the exterior
and sum over $j$ and cubes. The left side is at least $cVQ_M[w]$
and the right side at most $CVQ_{M+1}[w]$. This bounds the ratio
in $R_w$. Only a bounded number of the insertion factors
in the product can differ from one, by separation.
Changing $v$ to $v'$ changes the product only if a site lies in
one of the symmetric differences of balls determined by the jumps.
The expected number of such sites is $O(|v-v'|)$ by translation
invariance, since the intensity is $(N-2)/V$. This proves the
asserted Lipschitz bound.

\subsection{From a shell count to a volume derivative}\label{sec:derivative}

For linear interpolation $\widetilde w_\lambda=(1-\lambda)w+\lambda u$,
the derivative can act on any unordered pair. Integrate out
the location of its first member by translation invariance.
The factorials give $\binom N2(N-2)!/N!=1/2$. Thus
\begin{equation}\label{eq:interpolate-pair}
 \frac1V\frac{d}{d\lambda}\log Q_N[\widetilde w_\lambda]
 =\frac12\int (u(|v|)-w(|v|))R_{\widetilde w_\lambda}(v)\,dv .
\end{equation}

Here $v$ ranges over the Voronoi cell $D_V$ of the period
lattice about zero, so $|v|$ is the periodic distance. We
first work at fixed $V$ and $N\ge2$ where $Q_N(V)>0$.
Interpolate between $w_1$ and $w_d$ as $d\to1$. In rescaled
coordinates each boundary at pair distance one is a null set.
Dominated convergence gives continuity and positivity of the
denominator near $d=1$. It also gives convergence of the pair
insertion factors to $R_{w_1}(\omega)$ along any sequence of
displacements tending to a unit vector $\omega$ and any
interpolation parameters. The omitted interaction in $R$ is
essential here. The other factors at contact involve at least
one integrated position.

The derivative at $d=1$ of $V^{-1}\log Q_N[w_d]$ is therefore
$-\tfrac12\int_{\sph^2\cap D_V}R_{w_1}(\omega)\,d\omega$,
by integrating~\eqref{eq:interpolate-pair} over the interpolation
and taking the radial difference quotient. Each face plane of
$D_V$ meets the sphere in a surface null set, so the same limit
holds from either side even for short periods. The identity
$Q_N[w_d]=d^{3N}Q_N(V/d^3)$ and the invertibility of the
volume change give existence of the volume derivative and
\begin{equation}\label{eq:pair-pressure}
 \Pi_N(V)=\frac NV+
 \frac16\int_{\sph^2\cap D_V}R_{w_1}(\omega)\,d\omega .
\end{equation}
Indeed the scaling identity gives $3N/V-3\Pi_N(V)$ for the
diameter derivative above. The right side of~\eqref{eq:pair-pressure}
is continuous wherever $Q_N>0$, by the same dominated convergence
argument. For the thermodynamic limit, $D_V$ contains the
whole shell for sufficiently large volumes. Put
\[
 I=\tfrac12\int_{\sph^2} R_{w_1}(\omega)\,d\omega,\qquad
 F_\rho(d)=3\rho\log d+d^{-3}s(\rho d^3).
\]
For real $|z|<1/2$ take
\[
 w(r)=w_1(r)\exp\big(z\ind_{\{1\le r<1+h\}}\big),\qquad
 d=1+(1-e^z)h,\qquad G(z)=V^{-1}\log Q_N[w].
\]
Then $w_d-w$ is supported on $[1-h,1+h]$ with zero integral in
$dr$ and absolute integral at most $2|e^z-1|h$.
In~\eqref{eq:interpolate-pair} use $u=w_d$.
Replacing $r^2R_{\widetilde w_\lambda}(r\omega)$ by
$R_{\widetilde w_\lambda}(\omega)$ costs $O_\rho(|z|h^2)$ after
integration. Thus
\begin{align}
 G(z)&=3(N/V)\log d+V^{-1}\log Q_N(V/d^3)+O_\rho(|z|h^2),
    \label{eq:G}\\
 G'(0)&=h I+O_\rho(h^2).\label{eq:Gprime}
\end{align}
The derivative is the mean number of unordered pairs in the shell
per volume, so the second formula follows by the same Lipschitz
bound at $w_1$. As a logarithm of a moment generating function
up to a constant factor and shift, $G$ is convex.

Bound $G'(0)$ by secants at fixed negative and positive $z$.
Keep $h$ small enough that $\rho d^3$ is interior. Divide by
$h$ and use~\eqref{eq:canonical-limit} at fixed $h,z$.
The secant quotients bounding $I$ have limiting comparison values
$(F_\rho(d)-F_\rho(1))/(hz)$ up to $O_\rho(h)$. Since
\begin{equation}\label{eq:dualderiv}
 F_\rho'(d)=3\rho/d-3d^{-4}p(t_{\rho d^3}),
\end{equation}
as $h\downarrow0$ the lower and upper comparisons become
$3(p(t_\rho)-\rho)(e^z-1)/z$ for negative and positive $z$.
Send $z\to0$ and use~\eqref{eq:pair-pressure} to conclude
$\Pi_N(V)\to p(t_\rho)$.

For $\rho=\rhos/(1+\delta)$ this proves the asserted inner
limit $\nu\delta\,p(t_\rho)$. As $\delta\downarrow0$ we have
$t_\rho\to\infty$, since a supporting slope equal to $\rhos$
at finite $t$ would contradict strict convexity and the limiting
slope. By~\eqref{eq:rho},
$t_\rho\delta/(1+\delta)\to3$. By~\eqref{eq:p},
$p(t_\rho)/(\rhos t_\rho)\to1$, so $\nu\delta\,p(t_\rho)\to3$.

\subsection{Compression at fixed particle number}\label{sec:fixed}

We verify the finite-size coefficient of Salsburg and
Wood~\cite{sw} for every limiting configuration. Take any
packing in the reference cube at $V_0$. Its lift is saturated,
as any additional site could be added with all its period
translates, contrary to the Kepler bound. In a sufficiently
large multiple of this cube the right side of the sum
in~\eqref{eq:hale} is zero. Thus every star is ideal and the
lift is a Barlow packing.

Pin the first particle at the origin. Use one row $L_e$ for
each orbit of unoriented contacts under period translations,
retaining all contact images of a pair. A contact with a
translate of the same label has zero row. Balance at each site
in the lift gives $\sum_e L_e y=0$. A velocity in the common
kernel extends periodically to the lift. On each cell it is
a rigid infinitesimal motion by Section~\ref{sec:geometry}.
Two such motions agreeing on a triangle coincide. Since the
cells are face-connected, there is a single translation plus
a skew linear map. Periodicity annihilates the skew part on
three independent vectors, and the pin kills translation.
Thus on the unit sphere of the pinned coordinates
\[
 \max_e(-L_e\theta)\ge c>0
\]
by compactness. This makes each pinned maximizing configuration
isolated, since at fixed volume the contact inequalities for a
small perturbation $y$ imply
$c|y|\le C|y|^2$. Compactness therefore gives only finitely many
pinned labelled maximizers.

Scale the torus back to $V_0$ and put
$a=(1-(1+\delta)^{-2/3})/2$. For small $\delta$ all configurations
are near one of these maximizers by compactness. Write $y=r\theta$
for the displacement there. The inequalities for its contacts are
\[
 a+rL_e\theta+\tfrac12 r^2|\theta_j-\theta_i|^2\ge0,
\]
and noncontacts impose no local restriction. In a sufficiently
small fixed neighbourhood each admissible ray segment ends at
the first root for one of the contacts with $-L_e\theta\ge c/2$.
Indeed an edge with $-L_e\theta\ge c$ gives a root at most
$(1+O(a))a/c$ and excludes all larger radii in that neighbourhood.
Edges with $-L_e\theta<c/2$ cannot cut before that root.
Write $b=-L_e\theta$ and $D=|\theta_j-\theta_i|^2$.
For $b\ge c/2$ the first root is
\[
 \frac{2a}{b+\sqrt{b^2-2aD}} .
\]
After division by $a$ this is uniformly bounded above and
away from zero, with uniformly bounded derivative for small
$a$, since $D\le2$. The minimum of these normalized radii
is uniformly Lipschitz in $a$.

Polar integration in dimension $3(N-1)$, followed by restoration
of translation and the dilation, gives
\[
 Q_N(V_0(1+\delta))=\delta^{3(N-1)}H(\delta).
\]
Indeed the angular integral of the normalized radius to power
$3(N-1)$ divided by $3(N-1)$ has a positive lower bound and
is Lipschitz in $a$. We sum over the finitely many pinned
labelled packings and multiply by
$V_0(1+\delta)^N(a/\delta)^{3(N-1)}/N!$. The factor $a/\delta$
extends smoothly to $1/3$ at zero. Thus $H$ is Lipschitz and
bounded away from zero, and~\eqref{eq:pair-pressure} gives its
differentiability for small positive $\delta$. Consequently
\[
 E_m(\delta)=3(1-1/N)+\frac{\delta H'(\delta)}{NH(\delta)}
      \longrightarrow 3(1-1/N).
\]
Taking $m\to\infty$ proves the other equality in~\eqref{eq:eos}
and completes the main theorem.

\section{Proof of Theorem~\ref{th:bulk}}\label{sec:bulk}

The shape enters the pressure calculation through the space
available for test cubes, the volume derivative and the limiting
free energy. To make the estimates independent of shape,
we need to control the boundary using only the shortest period.

Use the Voronoi fundamental cell of the periods. It contains
a ball of radius $r_0$ equal to half the shortest period.
For fixed $D>0$ the fraction within $D$ of the boundary tends
to zero, since by convexity the contraction of the cell by
$1-D/r_0$ has boundary clearance at least $D$. Thus whole
cubes of any fixed grid occupy asymptotically full volume.
For an upper bound on the grand partition function, ignore all
interactions between the grid cubes and bound the remainder
by the ideal gas. For a lower bound, leave a margin of width
one inside each whole cube and leave the remainder empty.
The balls of radius one about the retained points stay in
the fundamental cell, so period translates cause no loss.
Sending the grid size to infinity gives the same pressure
$p(t)$ as in Section~\ref{sec:stars}.

The occupancy argument of Section~\ref{sec:commute} therefore
gives~\eqref{eq:canonical-limit}. In fact at each fixed $b$
the number of buffered boxes divided by $V$ still tends to
$(b+2)^{-3}$, so the rounding and adjustment of the total
count use $o(V)$ boxes. The insertion estimate in
Section~\ref{sec:pairs} requires only a positive proportion
of underfilled test cubes and translation invariance. The
same grid supplies those cubes. A boundary margin strictly
greater than $1+h$ in each cube protects the prescribed
insertion sites against all periodic copies of exterior
points. All local volume and Lipschitz bounds apply once the
shortest period exceeds $2(1+h)$.

Finally the sphere of radius $1+h$ and its interior lie in
$D_V$ for all sufficiently large volumes. The diameter changes
in Section~\ref{sec:derivative} preserve divergence of the
shortest period and take the limiting density to $\rho d^3$.
Thus~\eqref{eq:G} and~\eqref{eq:Gprime} apply, and the secants
there give $\Pi_N(V)\to p(t_\rho)$.

\section{Proof of Theorem~\ref{th:tori}}\label{sec:tori}

The bulk limit follows from Theorem~\ref{th:bulk}. In the
other order, a short period can make different images of a
single particle touch the same neighbour. The rigidity
calculation must retain all these contacts.

Fix a compatible torus. Its shortest reference period is at
least one, so any admissible configuration at $V_0$ lifts to
a packing. Every such lift is saturated by the same translation
argument as in Section~\ref{sec:fixed}. Work in a large integer
multiple of the period lattice. The local bounds of
Lemma~\ref{lem:hales} are independent of the lattice, and
the averaging there uses integer combinations of a lattice
basis. The Voronoi volumes sum to the volume of a period cell,
so equality in~\eqref{eq:hale} forces every star to be ideal.

Return to the original periods. The contact rows of
Section~\ref{sec:fixed} use the entire lift even if several
images are at distance one. At each vertex orbit the incident contact
vectors, counted with all images, sum to zero. The periods span $\R^3$, as required for the rigidity argument.
Only finitely many images occur within any bounded distance.
Noncontacts therefore have a positive margin near each fixed
maximizer. For $N\ge2$ the radial formula and the clipped
sphere integral~\eqref{eq:pair-pressure} give the claimed
fixed-size limit. For $N=1$, $Q_1(V)=V$ and the limit is zero.

As the shortest period diverges, the inscribed ball in the
Voronoi cell forces $V_0\to\infty$ and hence $N\to\infty$.
This gives three in the compression-first order. In the other
order Theorem~\ref{th:bulk} at $\rho=\rhos/(1+\delta)$ gives
the inner limit $\nu\delta\,p(t_\rho)$. Its limit is three by
Section~\ref{sec:derivative}.

\section{Discussion}

\subsection{Mathematical implications and limitations}

Counting the available displacements of a finite crystal
predicts the right coefficient for the gas even when the
volume goes to infinity first. The mechanisms differ. At
fixed size, pinning a particle removes translations, and the
other displacements contribute the power $3(N-1)$ of the
excess volume. In the bulk limit, the coefficient comes from
the cost of losing volume to the contact constraints. Proving
that this cost has a constant term makes it possible to pass
from pressure to density by secants.

The comparison maximizes over the choices of successive
layers. It determines the pressure without identifying a
preferred stacking. In particular, equality of the two
coefficients does not settle which structures dominate the
equilibrium measure.

\subsection{Open questions and promising directions}

Do the limits agree along every simultaneous approach to
close packing and infinite volume? For the cubes,
\cite[Theorem~AC]{collection} gives the value three if
$N^2\delta\to0$ or if $\delta^{-3}\log(1/\delta)=o(\log m)$.
The fixed-size argument here depends on isolation of the
maximizers, while the thin-shell comparison at an interior
density depends on finding space for extra particles. A
uniform estimate for the pressure derivative between these
regimes would address the joint limit.

Which layer sequences attain the largest contact entropy in
the limit? The averaging in Lemma~\ref{lem:poly} leaves the
sequence unchanged. Comparing distinct sequences could help
determine the relative stability of crystal structures
\cite{mh,els,cmpz,sunlayer}. The shapes of the distribution
peaks in Question~A of~\cite{ss} require information on local
displacements beyond the total volume of a contact polytope.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with literature
searches, the contact estimates, the comparison of ensembles,
the analysis of the limits, exposition, computations and
Lean formalization. Separate AI reviews examined the geometric
and analytic arguments and compared the formal statements
with the paper. No human verification is claimed.

\subsection{Lean formalization}

The Lean~4 development~\cite{lean} defines the hard-sphere
interaction, grand pressure, pinned contact volumes and periodic
canonical integrals. The integral uses fractional coordinates
and tests all period images for distinct labels. The theorem
\texttt{thermodynamic} proves existence and convexity of the
grand pressure along integer cube sides.

The pressure laws are conditional. The result
\texttt{pressureConstant} deduces~\eqref{eq:gamma}
and~\eqref{eq:p} from the contact volume bounds. The result
\texttt{supportingLimit} deduces~\eqref{eq:rho} from the expansion.
At fixed $\delta>0$, \texttt{canonicalPressureLimit} proves
convergence of \texttt{pressureAt} from the expansion, strict
convexity, a supporting activity, convergence of canonical
values and shell estimates. These include differentiability
of the tilted free energy $G$ at zero and the comparison
of $G'(0)$ with pressure.

Under the same hypotheses, \texttt{canonicalVolumeDerivative}
shows that \texttt{pressureAt} eventually equals the derivative
with respect to physical volume. The total derivative in Lean
vanishes at points of nondifferentiability, so its positive
limit implies eventual differentiability.

The result \texttt{pinnedLimit} deduces the finite-size law from
a radial factorization with a positive regular factor. The
combined implications \texttt{cubicLimits} and
\texttt{periodicLimits} require this input for all sufficiently
large indices. The geometric estimates, ensemble inputs,
identity~\eqref{eq:pair-pressure} and radial factorization
are proved in the text. The treatment of individual short
periods, compatibility and varying interior densities in
Theorem~\ref{th:bulk} lies outside Lean. The finite geometry
checks test contact ranks and periodic cells.

\end{document}